\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks,pdftitle={On the isomorphic classification of spaces of smooth functions},pdfsubject={Oscillatory kernels, conditional atoms and projective symbols}]{hyperref}
\usepackage{microtype}
\usepackage{enumitem}
\setlist{nosep}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}\newcommand{\T}{\mathbb T}\newcommand{\Z}{\mathbb Z}
\newcommand{\calP}{\mathcal P}\newcommand{\calQ}{\mathcal Q}
\newcommand{\rank}{\operatorname{rank}}\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Proj}{\mathbb P}
\newcommand{\supp}{\operatorname{supp}}

\title{On the isomorphic classification of spaces of smooth functions\\\large From Pe\l czy\'nski's question to the projective geometry of symbols}
\author{Artem Skvortsov}
\date{11 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We develop an oscillatory measure-kernel method for the isomorphic classification of Banach spaces of smooth functions. We first give an elementary answer to Pe\l czy\'nski's question: $C^1(I^n)$ and $C^1(I^m)$ are isomorphic only when $n=m$. We then show that, in dimensions at least two and for positive integer orders, both dimension and differentiability order are determined by the isomorphism class of $C^k(I^n)$. Finally, for a class of spaces defined by elliptic Fourier multiplier systems, we obtain a projective obstruction to arbitrary bounded linear surjections and deduce a continuum of pairwise nonisomorphic spaces defined by three differential operators of order six on the two-dimensional torus. The same method yields weak-star quotient obstructions at the $L^\infty$ endpoint. The three parts successively use oscillation directions, conditional atoms and the geometry of principal symbols.
\end{abstract}
\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}
Recent work of Samir Hamad on Lipschitz-free spaces and Sobolev spaces \cite{hamadfree,hamadsob} has made it possible to approach a number of longstanding questions about the isomorphic classification of Banach spaces by an oscillatory measure-kernel method. We are grateful to Samir Hamad for the ideas in these papers, which inspired the present investigation. We adapt and develop this technique in three successive applications.

First, we answer the question of Pe\l czy\'nski concerning the isomorphism of $C^1$ spaces on cubes of different dimensions. In particular, $C^1(I^2)$ and $C^1(I^3)$ are not isomorphic; indeed there is no bounded linear surjection from the former onto the latter. The proof is elementary apart from standard functional analysis and measure theory, and we give it first in its own right.

Second, we distinguish all the spaces $C^k(I^n)$ with $k\ge1$ and $n\ge2$. The new ingredient is that full rank in the measure representation can be located on conditional atoms, where a theorem on singular measures gives information about the geometry of the highest derivatives. This resolves the cases not distinguished by the binomial invariant of \cite{binomial}. The one-dimensional and zero-order cases belong to one exceptional class. We also treat the natural weak-star category of the corresponding Sobolev spaces.

Third, we consider the more general spaces $C^{\mathcal T}$ determined by finite systems of Fourier multipliers, continuing the investigations of \cite{gk,gks,st}. The lists of highest-order derivatives in the second part are special instances of vector symbols. By studying the projective images of such symbols, we obtain a geometric obstruction to isomorphisms and quotients. In particular, we completely classify a concrete one-parameter family of three-operator systems. We do not assert a complete classification of arbitrary multiplier spaces: the hypotheses and the available partial converse are stated explicitly.

The first part requires neither tensors nor microlocal analysis. In the second we describe symmetric powers simply as lists of monomials, and in the third we introduce pseudodifferential operators only where they are needed. The common starting point throughout is the measure representation of an arbitrary bounded operator, not an assumption of translation invariance.

\noindent\textit{Draft note.} This manuscript consolidates the earlier notes \cite{c1note,skv,binomial} and the subsequent research draft on symbol geometry. The text was prepared with AI assistance. The text of the most advanced sections will be reviewed and rewritten by a human, although the author is confident in its mathematical correctness.
\tableofcontents
\newpage
\section{On Pe\l czy\'nski's question concerning the isomorphism of \texorpdfstring{$C^1$}{C1} spaces}
\label{firstpart}
We begin with the simplest application. It contains the main oscillatory idea, without the measure slicing and the tensor notation required later. Write $I=[0,1]$ and $Q_d=I^d$. All spaces and operators are real unless otherwise stated. The symbol $\simeq$ denotes a bounded linear isomorphism.

\begin{theorem}\label{c1main}
If $m>n$, there is no bounded linear surjective operator $T:C^1(I^n)\to C^1(I^m)$. In particular,
\[
 C^1(I^n)\simeq C^1(I^m)\quad\Longleftrightarrow\quad n=m.
\]
\end{theorem}
We shall use the elementary fact that $C^1(I^n)\simeq C^1(I^n)/\R$. Indeed, restriction to the first coordinate axis and extension by the first coordinate split off $C^1(I)$, which is isomorphic to $C(I)\oplus\R$ by integration. Removing the constants replaces this summand by $C(I)$, isomorphic to $C(I)\oplus\R$ by Miljutin's theorem \cite{miljutin}. Put
\[
 X_n=C^1(I^n)/\R,\qquad \|f\|_{X_n}=\|\nabla f\|_\infty.
\]
Whenever necessary, elements of $X_n$ are identified with their representatives vanishing at the origin. It suffices to prove that there is no bounded linear surjection $T:X_n\to X_m$ for $m>n$.

\subsection{Representation of an operator by a measure}
\begin{lemma}\label{c1kernel}
For every bounded linear operator $T:X_n\to X_m$, there exist a finite positive measure $E$ on $I^m\times I^n$ and a bounded measurable matrix field $B:I^m\times I^n\to\mathcal L(\R^n,\R^m)$ such that
\begin{equation}\label{c1repr}
 \int_{I^m}\alpha(x)\nabla(Tf)(x)\,dx
 =\int_{I^m\times I^n}\alpha(x)B(x,y)\nabla f(y)\,dE(x,y)
\end{equation}
for every $\alpha\in C(I^m)$ and $f\in X_n$. Moreover, the projection of $E$ onto the first coordinate is absolutely continuous with respect to Lebesgue measure.
\end{lemma}
\begin{proof}
Since a function is determined by its gradient up to an additive constant, the bounded operator $S(\nabla f)=\nabla(Tf)$ is well defined. On functions of the form $H(x,y)=\sum_j\alpha_j(x)\nabla f_j(y)$ consider the linear map
\[
 \Lambda(H)=\sum_j\int_{I^m}\alpha_j(x)S(\nabla f_j)(x)\,dx.
\]
For every fixed $x$, the linear combination with coefficients $\alpha_j(x)$ belongs to the domain of $S$. Thus
\[
 |\Lambda(H)|\le \|T\|\int_{I^m}\sup_y|H(x,y)|\,dx.
\]
By Hahn--Banach, extend the coordinates of $\Lambda$ to continuous vector fields on $I^m\times I^n$, preserving the corresponding estimates. In particular, the extensions are bounded for the uniform norm and, by the Riesz representation theorem, are represented by measures. Let $E$ be the sum of their total variations and $B$ the matrix of Radon--Nikodym derivatives. Note that the original estimate was obtained in the integral norm with respect to $x$, rather than the uniform norm. Consequently, testing functions supported in $U\times I^n$ and using regularity gives $E(U\times I^n)\le C\|T\||U|$ for Borel $U\subset I^m$. This proves the assertion.
\end{proof}

\subsection{Direction of oscillations}
Fix $d\in S^{m-1}$ and an arbitrary bounded sequence $(f_j)$ in $X_n$. Put
\[
 h_j(x,y)=\cos\langle jd,x\rangle\nabla f_j(y).
\]
The sequence is bounded in $L^\infty(E;\R^n)$. By separability of $L^1(E)$, we may extract a weak-star convergent subsequence.
\begin{lemma}\label{c1osc}
If along some subsequence $h_j\rightharpoonup^*h$, then $Bh\in\R d$ $E$-almost everywhere.
\end{lemma}
\begin{proof}
Take $v\perp d$. We need to show that $\langle v,Bh\rangle=0$ almost everywhere. Take $\alpha\in C_c^\infty((0,1)^m)$ and $\beta\in C_c^\infty(\R^n)$ and consider
\[
 \int\alpha(x)\beta(y)\langle v,Bh_j\rangle\,dE.
\]
At this point, all we can really do with the matrix $B$ is return to $T$ via formula \eqref{c1repr}. To do so, we bring $\beta$ inside the gradient by the Leibniz rule:
\[
 \beta\nabla f_j=\nabla(\beta f_j)-f_j\nabla\beta.
\]
The integral is consequently the difference of
\begin{align*}
 &\int\alpha(x)\cos\langle jd,x\rangle\langle v,B\nabla(\beta f_j)\rangle\,dE,\\
 &\int\alpha(x)\cos\langle jd,x\rangle f_j(y)\langle v,B\nabla\beta\rangle\,dE.
\end{align*}
We show that both terms tend to zero. By \eqref{c1repr}, the first equals
\[
 \int_{I^m}\alpha(x)\cos\langle jd,x\rangle\partial_v T(\beta f_j)(x)\,dx.
\]
Integrating by parts in the direction $v$ and using $v\perp d$, this is
\[
 -\int_{I^m}\partial_v\alpha(x)\cos\langle jd,x\rangle T(\beta f_j)(x)\,dx.
\]
Choose the representatives of $T(\beta f_j)$ vanishing at the origin. Integrating once more in the direction $d$, we obtain
\[
 \frac1j\int_{I^m}\sin\langle jd,x\rangle
 \partial_d\bigl(\partial_v\alpha\,T(\beta f_j)\bigr)(x)\,dx.
\]
Since the sequence $T(\beta f_j)$ is uniformly bounded in $C^1$, this is $O(j^{-1})$. For the second term, for each fixed continuous $g$ the projection of the measure $g(y)\alpha(x)\langle v,B\nabla\beta\rangle\,dE$ onto the first coordinate is absolutely continuous. By Riemann--Lebesgue,
\[
 \int\cos\langle jd,x\rangle g(y)\alpha(x)\langle v,B\nabla\beta\rangle\,dE\to0.
\]
But $(f_j)$, with the indicated representatives, is relatively compact in the uniform norm by Arzel\`a--Ascoli. The functionals in question are uniformly bounded, so convergence is uniform on this family. The second integral also tends to zero. Passing to the weak-star limit gives $\int\alpha(x)\beta(y)\langle v,Bh\rangle\,dE=0$. Since $E(\partial I^m\times I^n)=0$, the linear span of these products is dense in $L^1(E)$. Hence $\langle v,Bh\rangle=0$ almost everywhere. Taking $v$ from a basis of $d^\perp$ proves the lemma.
\end{proof}

\subsection{Proof of the theorem}
\begin{proof}[Proof of Theorem \ref{c1main}]
Suppose $m>n$. For every $(x,y)$, the space $\ran B(x,y)$ has dimension at most $n$, hence its intersection with $S^{m-1}$ has spherical measure zero. The incidence set $\{(x,y,d):d\in\ran B(x,y)\}$ is measurable: membership can be expressed by $\inf_{a\in\mathbb Q^n}|d-Ba|=0$. By Fubini there is a direction $d\in S^{m-1}$ such that $d\notin\ran B(x,y)$ for $E$-almost every $(x,y)$.

Choose $\rho\in C_c^\infty((0,1)^m)$, $\rho\ge0$, $\int\rho=1$. Put $F_{j,d}(x)=\rho(x)\cos\langle jd,x\rangle d$ and $\mu_{j,d}=-\operatorname{div}F_{j,d}$. The corresponding functional on $X_m$ is
\[
 \mu_{j,d}(g)=\int_{I^m}\rho(x)\cos\langle jd,x\rangle\langle d,\nabla g(x)\rangle\,dx.
\]
Suppose $T$ is surjective. Consider $g_j(x)=j^{-1}\sin\langle jd,x\rangle$. Then $\|g_j\|_{X_m}\le1$ and
\begin{equation}\label{c1moment}
 \mu_{j,d}(g_j)=\int\rho(x)\cos^2\langle jd,x\rangle\,dx\to\tfrac12.
\end{equation}
The open mapping theorem gives uniformly bounded lifts $f_j\in X_n$ with $Tf_j=g_j$. As before, pass to a subsequence so that $h_j(x,y)=\cos\langle jd,x\rangle\nabla f_j(y)$ converges weak-star to $h$. Lemma \ref{c1osc} gives $Bh\in\R d$ almost everywhere. By our choice of direction, $\ran B\cap\R d=\{0\}$ almost everywhere, so $Bh=0$. Finally, by Lemma \ref{c1kernel},
\[
 \mu_{j,d}(Tf_j)=\int\rho(x)\langle d,Bh_j\rangle\,dE
 \longrightarrow\int\rho(x)\langle d,Bh\rangle\,dE=0.
\]
This contradicts \eqref{c1moment}. The isomorphism assertion follows by applying the quotient obstruction in both directions.
\end{proof}

This completes the first application. The two essential steps were the measure representation and the fact that high-frequency oscillations in direction $d$ force the limiting image to lie on the line $\R d$. Neither step assumed that the original operator was local or commuted with translations. We now ask what happens when the gradient is replaced by the collection of derivatives of a higher order.

\section{Dimension and differentiability order of \texorpdfstring{$C^k$}{Ck} spaces on cubes}\label{cubepart}
The preceding proof has an immediate higher-order analogue, but the dimension inequality it gives is no longer sufficient by itself. Different pairs of dimension and order can yield the same number of highest-order derivatives. We shall recover more information from the same matrix kernel by locating its full-rank part on conditional atoms and then examining those atoms.

For $s\ge0$, let $C^s(Q_d)$ carry the norm $\max_{|\alpha|\le s}\|\partial^\alpha f\|_\infty$; derivatives on the interior extend continuously to the cube. Write $D^j f$ for the list of derivatives of order $j$. For clarity, write
\[
 v_j(\eta)=(\eta^\alpha)_{|\alpha|=j},\qquad
 b(d,j)=\binom{d+j-1}{j}.
\]
These lists have $b(d,j)$ entries. For example, in two variables $v_2(s,t)=(s^2,st,t^2)$, corresponding to the three derivatives $f_{11},f_{12},f_{22}$. The coordinate space is the symmetric tensor space $\operatorname{Sym}^j\R^d$, and $v_j(\eta)$ is often denoted by $\eta^{\otimes j}$. We shall mostly use the list notation: no tensor operations beyond this identification are required. For $j=0$ the list is a scalar.

\begin{theorem}\label{cubemain}
Let $k,u\ge1$. A bounded linear surjection $T:C^k(Q_n)\to C^u(Q_m)$ requires $b(n,k)\ge b(m,u)$. If equality holds and $m\ge2$, then $m\le n$ and $k\mid u$.
\end{theorem}
\begin{corollary}[Classification]\label{cubeclass}
For $n,m\ge2$ and $k,u\ge1$,
\[
 C^k(Q_n)\simeq C^u(Q_m)\quad\Longleftrightarrow\quad(n,k)=(m,u).
\]
All spaces with $d=1$ or $s=0$ constitute one further class, that of $C(I)$.
\end{corollary}
\begin{proof}[Proof of the corollary, assuming the theorem]
Apply the theorem in both directions. The binomial coefficients must agree; for $n,m\ge2$, the dimension inequalities give $n=m$, and strict increase in the order gives $k=u$. In one dimension the highest derivative and initial values identify $C^s(I)$ with $C(I)\oplus\R^s$. By Miljutin's theorem \cite{miljutin} this space and every $C(Q_d)$ are isomorphic to $C(I)$. The binomial inequality applied to a surjection from $C^1(I)$ separates the exceptional class from all the others.
\end{proof}
The binomial inequality appeared in \cite{binomial}. The new step at equality is to recover from the surjection an invertible linear map $L$ between the coordinate spaces of the highest derivatives such that every $L v_u(\xi)$ is a scalar multiple of some $v_k(\eta)$.

\subsection{The same kernel, with derivatives of all orders}
Put $K=Q_n$, $X=Q_m$, $V_j=\R^{b(n,j)}$, $V=V_k$. Let $W,F$ be finite-dimensional real spaces, $S:C^k(K)\to L^\infty(X;W)$ bounded, and $C:\R^m\to\mathcal L(W,F)$ linear. Assume the distributional constraint
\begin{equation}\label{cubeconstraint}
 \int_X C(\nabla\phi)Sf\,dx=0\qquad(f\in C^k(K),\ \phi\in C_c^\infty(X^\circ)).
\end{equation}
In the application $S=D^uT$ and this is just commutation of derivatives.

As in Lemma \ref{c1kernel}, there is a finite positive measure $\lambda$ on $X\times K$, with bounded Borel maps $B_j(x,z):V_j\to W$, such that
\begin{equation}\label{cuberepr}
 \int_X a(x)Sf(x)\,dx=\sum_{j=0}^k\int a(x)B_j(x,z)D^jf(z)\,d\lambda(x,z),
 \qquad (\pi_x)_\#\lambda\le C_S\,dx.
\end{equation}
For completeness, embed $C^k(K)$ as the closed space of lists $Jf=(D^jf)_{j=0}^k$ in $C(K;\bigoplus_j V_j)$ with the coordinate maximum norm. On sums $\sum_i a_i(x)Jf_i(z)$ use the functional $\sum_i\int a_i Sf_i$. Its bound is $C_S\int\sup_z|\sum_i a_i(x)Jf_i(z)|\,dx$: outside one null set the pointwise operator-norm bound holds for all rational combinations of the finitely many $f_i$, hence all real combinations. Apply Hahn--Banach and Riesz coordinatewise as in the first part, and test supports in output open sets to obtain the marginal bound. This proves \eqref{cuberepr}, also for $k=0$ with arbitrary compact metrizable $K$.

Write $B=B_k$, and disintegrate over the input variable:
\[
 \lambda(dx,dz)=\lambda_z(dx)\,\nu(dz),\qquad
 \mathcal A=\{(x,z):\lambda_z\{x\}>0\}.
\]
The second marginal is $\nu$, and $\lambda_z$ are Borel probability kernels. The set $\mathcal A$ is Borel by diagonal integration. These are \emph{conditional atoms}: they need not be atoms of $\lambda$ itself. This distinction matters because the first marginal of $\lambda$ has a density.

\subsection{Full rank on conditional atoms}\label{cuberanksec}
\begin{lemma}\label{cuberank}
Let $D=\{\xi:1<|\xi|<2\}$. Suppose that for almost every $\xi\in D$, $\ker C(\xi)=\R w(\xi)$ for a Borel map $w:D\to W\setminus\{0\}$, and there exist $f_r\in C^k(K)$, uniformly bounded in $C^k$, with
\begin{equation}\label{cubemoment}
 \lim_{r\to\infty}\int_X a(x)\cos(r\xi\cdot x)Sf_r(x)\,dx
 =\tfrac12 w(\xi)\int_X a(x)\,dx\qquad(a\in C(X)).
\end{equation}
Assume also that for every proper linear subspace $H\subset W$ the set $\{\xi:w(\xi)\in H\}$ has measure zero. Then, setting $E=\mathcal A\cap\{\rank B=\dim W\}$, there exists $c>0$ such that $\lambda(E\cap(U\times K))\ge c|U|$ for every Borel $U\subset X$. In particular $\dim V\ge\dim W$.
\end{lemma}
\begin{proof}
As in the first part, the incidence condition is Borel and Fubini gives, for almost every $\xi$, $w(\xi)\notin\ran B(x,z)$ at almost every rank-deficient pair. This time we also need the contribution of the nonatomic fibres to disappear. Set $M=1_{\mathcal A^c}B$. For $a\in C(X)$ we have
\begin{equation}\label{cubewiener}
 \int_D\int_K\left|\int_X e^{ir\xi\cdot x}a(x)M(x,z)\,d\lambda_z(x)\right|^2d\nu(z)d\xi\longrightarrow0.
\end{equation}
Indeed, expand the square using two copies $x,x'$ of $\lambda_z$. Off the diagonal the factor $\int_D e^{ir\xi\cdot(x-x')}d\xi$ tends to zero by Riemann--Lebesgue. On the diagonal only atoms can contribute, and $M$ vanishes there. Dominated convergence proves the assertion. This is the one additional observation needed to locate the rank on atoms rather than somewhere in the kernel.

Choose a countable dense family $(a_j)$ in $C(X)$, including $1$. Denote the left side of \eqref{cubewiener} by $I_r(a)$. Choose $r_\ell$ increasing with $\sum_{j\le\ell}I_{r_\ell}(a_j)\le2^{-\ell}$. Tonelli gives, for almost every $\xi$, convergence to zero of the inner squared $L^2(\nu)$ norm along this subsequence, for every $j$. Fix such a $\xi$ satisfying all the other almost-everywhere conditions. Write $c_r(x)=\cos(r\xi\cdot x)$ and extract a further subsequence on which $h_r=c_rD^kf_r\rightharpoonup^*h$ in $L^\infty(\lambda;V)$.

We now repeat the oscillation argument of Lemma \ref{c1osc}. Take $a\in C_c^\infty(X^\circ)$ and a smooth $\beta$ on $K$. Use \eqref{cubeconstraint} with $\phi=a\sin(r\xi\cdot x)/r$ and input $\beta f_r$. By Leibniz' rule and \eqref{cuberepr},
\[
 \int a(x)\beta(z)C(\xi)B h_r\,d\lambda
 =\int_X ac_r C(\xi)S(\beta f_r)\,dx+o(1)=o(1).
\]
Here the derivative falling on $a$ gives $O(r^{-1})$. All other errors contain lower derivatives of $f_r$, relatively compact in the uniform norm by Arzel\`a--Ascoli. Against any fixed bounded coefficient times $c_r$, each fixed continuous input field gives decay by the marginal bound and Riemann--Lebesgue; a finite net makes this uniform on compact families. By density of products and the nullity of the output boundary we obtain
\begin{equation}\label{cubeosc}
 C(\xi)Bh=0\qquad\lambda\text{-a.e.}
\end{equation}
For $k=0$ no lower derivatives occur and one uses continuous $\beta$ directly on any compact metrizable input.

By the incidence condition and the one-dimensional kernel, $Bh=0$ at rank-deficient pairs. For each $a_j$ the contribution from $\mathcal A^c$ tends to zero by Cauchy--Schwarz in $\nu$, boundedness of $D^kf_r$, and \eqref{cubewiener} along our subsequence. Uniform approximation extends this to all continuous $a$. Using \eqref{cuberepr} with $ac_r$, discarding the lower derivatives as before and using \eqref{cubemoment}, we get
\[
 \int_E a(x)Bh\,d\lambda=\tfrac12 w(\xi)\int_X a(x)\,dx.
\]
Uniqueness of finite vector measures gives $(\pi_x)_\#(1_E Bh\lambda)=\tfrac12 w(\xi)\,dx$. Therefore
\[
 \tfrac12|w(\xi)|\,|U|\le\|B\|_\infty\|h\|_\infty\lambda(E\cap(U\times K)).
\]
The product of norms is nonzero and finite. This proves the lemma.
\end{proof}

\subsection{What can a matrix at an atom do? Slicing and the wave cone}
If the two highest-derivative lists have the same length, Lemma \ref{cuberank} supplies an invertible matrix on conditional atoms. The next step is to show that this matrix respects the lines determined by the symbols. It is the only step of the cube argument that requires a deep external theorem.
\begin{lemma}\label{cubeslice}
Assume $k\ge1$ and \eqref{cubeconstraint}. Fix $a\in C_c^\infty(X^\circ)$, $a\ge0$. For $\lambda$-almost every $(x,z)\in\mathcal A$ with $a(x)>0$,
\begin{equation}\label{cubewave}
 \forall\xi\in S^{m-1}\quad\exists\eta\in S^{n-1}:\quad C(\xi)B(x,z)v_k(\eta)=0.
\end{equation}
No surjectivity or rank-one assumption is required for this lemma.
\end{lemma}
\begin{proof}
\emph{Recovering an atom from its projection.} For a unit direction $\xi$, put $s(x)=\xi\cdot x$, $P(x,z)=(s(x),z)$ and choose an open bounded interval $J$ containing $s(X)$. Define $p(t,z)=\lambda_z\{x:s(x)=t\}$ and $G=\{(t,z):p(t,z)>0\}$. All are Borel. Each section at fixed $z$ is countable, so
\begin{equation}\label{cubegnull}
 (dt\otimes\nu)(G)=0,\qquad(dt\otimes dz)(G)=0.
\end{equation}
For surface-almost every $\xi$,
\[
 \int_K\iint 1_{\{x\ne x',\ s(x)=s(x')\}}\,d\lambda_z(x)d\lambda_z(x')d\nu(z)=0,
\]
by Fubini, since the exceptional directions for distinct $x,x'$ lie in a great subsphere. Fix such a direction. For $\lambda$-a.e. $(x,z)$, $\lambda_z\{x'\ne x:s(x')=s(x)\}=0$. Consequently $P^{-1}G=\mathcal A$ modulo $\lambda$ and on $\mathcal A$ we recover $x=X_*(s(x),z)$, where on $G$
\[
 X_*(t,z)=\frac{\int_{s(x')=t}x'\,d\lambda_z(x')}{p(t,z)}.
\]

\emph{The sliced equation.} For $\psi\in C_c^\infty(J)$ let $\Psi(s)=\int_J1_{\{t<s\}}\psi(t)dt$. Apply \eqref{cubeconstraint} to $\phi=a\Psi(s(x))$:
\begin{equation}\label{cubesliced}
 0=\int_X a(x)\psi(s(x))C(\xi)Sf(x)\,dx+\int_X\Psi(s(x))C(\nabla a(x))Sf(x)\,dx.
\end{equation}
After inserting \eqref{cuberepr}, the second term contains integrals of the form
\[
 \int_X\Psi(s(x))b(x,z)d\lambda_z(x)
 =\int_J\psi(t)\int_{s(x)>t}b(x,z)d\lambda_z(x)\,dt.
\]
The crucial fact is that the error is now absolutely continuous in $t$, even conditionally on $z$, while the first term retains the atoms in $G$.

Let $\rho=P_\#\lambda$, $\tau=\rho+dt\otimes\nu$, and define matrix-valued measures
\[
 M_j=P_\#(aC(\xi)B_j\lambda)+H_j(t,z)dt\,d\nu(z),\quad
 H_j(t,z)=\int_{s(x)>t}C(\nabla a(x))B_j(x,z)d\lambda_z(x).
\]
Their densities $R_j=dM_j/d\tau$ are bounded. On $G$ the correction has no mass by \eqref{cubegnull}, and recovery of the atom gives, $\rho$-almost everywhere,
\begin{equation}\label{cuberho}
 R_j(t,z)=a(X_*(t,z))C(\xi)B_j(X_*(t,z),z).
\end{equation}
The $t$-marginal of $\rho$ is absolutely continuous, by the first marginal bound and the nonzero linear map $s$. Thus $\tau(dt,dz)=dt\,\tau_t(dz)$ with finite positive $\tau_t$ a.e. From \eqref{cubesliced} and uniqueness of distributions,
\[
 \sum_{j=0}^k\int_K R_j(t,z)D^jf(z)\,d\tau_t(z)=0
\]
for almost every $t$ and every $f\in C^k(K)$; separability allows one common full-measure set of $t$.

\emph{The wave cone on a slice.} Extend the matrix tuple measure $(R_0,\ldots,R_k)\tau_t$ by zero to $\R^n$. Testing on restrictions of compactly supported smooth functions gives the constant-coefficient PDE
\[
 \sum_{j=0}^k(-1)^j\sum_{|\alpha|=j}\partial_z^\alpha(R_{j,\alpha}\tau_t)=0.
\]
Here $R_{j,\alpha}$ denotes the column indexed by $\alpha$. This includes any mass on the boundary of $K$. The principal symbol, up to a nonzero common factor, sends a tuple $(U_j)_j$ to $U_k v_k(\eta)$.

The theorem of De Philippis and Rindler \cite[Theorem 1.1]{dpr} says that the polar of the singular part of a finite vector measure satisfying such a PDE lies in the union of the kernels of its principal symbol over unit directions. Since $G_t$ is Lebesgue null for almost every $t$ by \eqref{cubegnull}, apply the theorem there to the entire tuple of matrices at once. For $\tau_t$-almost every $z\in G_t$ there exists $\eta\in S^{n-1}$ with $R_k(t,z)v_k(\eta)=0$. This also holds where the tuple is zero. Using the full tuple gives a single direction for all rows, which is essential.

The condition is Borel by minimization over the compact sphere. Integrate in $t$, use \eqref{cuberho} and pull back to $\mathcal A$. This proves \eqref{cubewave} for the fixed direction, outside a possibly direction-dependent null set. Choose a countable dense set of admissible $\xi$, intersect the full-measure sets, and approximate any other direction by this dense set. Compactness of $S^{n-1}$ and continuity yield \eqref{cubewave} simultaneously for every $\xi$.
\end{proof}

\subsection{From the matrix to dimension and order}
\begin{proof}[Proof of Theorem \ref{cubemain}]
For $m=1$ the binomial inequality is automatic, so assume $m\ge2$. Set $S=D^uT$, $W=\R^{b(m,u)}$, and define $C$ by
\[
 (C(v)H)_{ab\gamma}=v_aH_{\gamma+e_b}-v_bH_{\gamma+e_a},\quad 1\le a<b\le m,\quad |\gamma|=u-1.
\]
Commutation of distributional derivatives gives \eqref{cubeconstraint}. If $v\ne0$, fixing a nonzero coordinate $v_a$, the kernel equations determine every entry from $H_{ue_a}$ by successively replacing indices. Hence $\ker C(v)=\R v_u(v)$. The map $w(\xi)=v_u(\xi)$ avoids every fixed proper subspace almost everywhere, since a nonzero annihilating functional gives a nonzero homogeneous polynomial. The open mapping theorem supplies uniformly bounded lifts of the targets
\[
 Tf_r=r^{-u}\cos(r\xi\cdot x-\pi u/2),\qquad Sf_r=\cos(r\xi\cdot x)v_u(\xi).
\]
This verifies Lemma \ref{cuberank}, giving the binomial inequality. At equality, choose $a\ge0$ smooth and supported in the interior so that the full-rank conditional atoms with $a>0$ have positive measure. Choose one such pair in the full-measure set of Lemma \ref{cubeslice}. Its matrix $B$ is invertible. For every unit $\xi$ there is a unit $\eta$ with $Bv_k(\eta)\in\R v_u(\xi)$, a nonzero vector by invertibility. Thus $L=B^{-1}$ satisfies
\begin{equation}\label{cubeline}
 L v_u(\xi)\in\{c v_k(\eta):c\in\R,\ \eta\in\R^n\}.
\end{equation}

\emph{The dimension inequality.} Put $\mathcal V_{d,s}=\{c v_s(v):c\in\R,\ v\in\R^d\}$. Away from zero this is a smooth $d$-dimensional manifold. Indeed, where the coordinate $P_{se_i}$ is nonzero, use coordinates $t=P_{se_i}$ and $q_j=P_{(s-1)e_i+e_j}/t$ for $j\ne i$, with $q_i=1$. Then $P_\alpha=t\prod_j q_j^{\alpha_j}$. These charts cover the punctured cone. By \eqref{cubeline}, $L(\mathcal V_{m,u})\subset\mathcal V_{n,k}$; its restriction to tangent spaces is injective, so $m\le n$.

\emph{Divisibility.} We include the algebraic argument, following the polynomial method of \cite{hamadsob}. Write $P_\alpha(\xi)=(Lv_u(\xi))_\alpha$ for $|\alpha|=k$, and $h_i=P_{(k-1)e_1+e_i}$ for $1\le i\le n$. The $P_\alpha$ form a basis of the homogeneous polynomials of degree $u$. In particular $h_1\ne0$ as a polynomial, and the $P_\alpha$ have no nonconstant common divisor, as such a divisor would divide both $\xi_1^u$ and $\xi_2^u$. Write $h_i=gp_i$ after extracting a greatest common divisor. Where $h_1\ne0$, \eqref{cubeline} gives $p_i/p_1=\eta_i/\eta_1$. Consequently, in the fraction field,
\[
 P_\alpha=c\prod_i p_i^{\alpha_i},\qquad c=h_1/p_1^k.
\]
These identities follow by clearing denominators on a nonempty open set. The reduced denominator of $c$ divides every $p_i^k$ by taking $\alpha=ke_i$, so it is a unit. Thus $c$ is a polynomial dividing all $P_\alpha$, hence a nonzero constant. Taking degrees in $h_1=cp_1^k$ gives $u=k\deg p_1$. This completes the proof.
\end{proof}

For instance, at $b=3$ there is no quotient $C^2(Q_2)\twoheadrightarrow C^1(Q_3)$, by the dimension inequality at equality. At $b=6$ there are no quotients in either direction between $C^5(Q_2)$ and $C^2(Q_3)$: one direction fails by dimension and the other by $2\nmid5$. These illustrate why the binomial invariant alone was not sufficient. In general we give necessary conditions for quotients, not a complete quotient classification; for instance the existence of a surjection $C^1(Q_3)\to C^2(Q_2)$ is not decided here.

\subsection{The Sobolev endpoint on cubes}
Write $E_{d,s}=W^{s,\infty}(Q_d^\circ)$ with the maximum of the $L^\infty$ norms of the derivatives through order $s$. Its natural weak-star topology comes from the embedding into $J_{d,s}=\bigoplus_{j=0}^s L^\infty(Q_d;\R^{b(d,j)})$ by the jet $Jf$. The image is weak-star closed by the distributional equalities $\partial^\alpha f_0=f_\alpha$. With $J_{d,s,*}$ the sum of the corresponding $L^1$ spaces with the dual norm, the natural predual is
\[
 P_{d,s}=J_{d,s,*}/(JE_{d,s})^\perp,\qquad E_{d,s}=P_{d,s}^*.
\]
\begin{proposition}\label{cubeweak}
For a bounded weak-star continuous linear surjection $E_{n,k}\to E_{m,u}$, $k,u\ge1$, the restrictions of Theorem \ref{cubemain} hold.
\end{proposition}
\begin{proof}
Restrict $S=D^uT$ to $C^k(Q_n)$. The constraint is unchanged, and the only hypothesis of Lemma \ref{cuberank} needing verification is \eqref{cubemoment}. Let $g_r=r^{-u}\cos(r\xi\cdot x-\pi u/2)$ and choose bounded lifts $F_r$ in $E_{n,k}$. Every $F$ in this space can be approximated weak-star by smooth functions on a neighbourhood of $Q_n$ with uniformly bounded $C^k$ norms. Indeed, for $q=(1/2,\ldots,1/2)$, $A_\delta(z)=q+(1-2\delta)(z-q)$ and a smooth nonnegative mollifier $\theta_{\delta/2}$ of mass one supported in the ball of radius $\delta/2$, set
\[
 F_\delta(z)=\int\theta_{\delta/2}(y)F(A_\delta(z)-y)\,dy,\quad0<\delta<1/4.
\]
Its derivatives are the corresponding averages times $(1-2\delta)^{|\alpha|}$, so $\|F_\delta\|_{C^k}\le\|F\|_{E_{n,k}}$. At Lebesgue points they converge to the derivatives of $F$, since the averaging balls remain at distance $O(\delta)$ and have kernels bounded by $O(\delta^{-n})$. Dominated convergence against $L^1$ tests proves weak-star convergence of all jets.

Choose a dense sequence $(a_j)$ in $C(Q_m)$. By weak-star continuity of $T$, for each fixed $r$ choose $f_r=(F_r)_{\delta_r}$ so that
\[
 \left|\int a_j\cos(r\xi\cdot x)(Sf_r-D^ug_r)\,dx\right|\le r^{-1}\qquad(j\le r).
\]
The smooth lifts are uniformly bounded. Riemann--Lebesgue and uniform approximation verify \eqref{cubemoment} for every continuous $a$. Lemmas \ref{cuberank} and \ref{cubeslice}, followed by the same algebraic argument, prove the proposition.
\end{proof}
\begin{corollary}\label{cubeweakclass}
For $n,m\ge2$ and $k,u\ge1$, $E_{n,k}\simeq_{w^*}E_{m,u}$ if and only if $(n,k)=(m,u)$. The remaining spaces ($d=1$ or $s=0$) form the class of $L^\infty(I)$ in its natural weak-star topology. Equivalently, the natural preduals have the same classification, with exceptional class $L^1(I)$.
\end{corollary}
\begin{proof}
Apply Proposition \ref{cubeweak} in both directions. For $s=0$, a measure-space isomorphism between the Lebesgue cube and interval induces a weak-star isomorphism. In dimension one, the highest derivative and the initial values identify $E_{1,s}$ with $L^\infty(I)\oplus\R^s$. The traces are weak-star continuous by
\[
 f^{(j)}(0)=\int_0^1 f^{(j)}(t)dt-\int_0^1(1-t)f^{(j+1)}(t)dt\qquad(j<s).
\]
The inverse uses Volterra integration, weak-star continuous by Fubini, and polynomial terms. A countable measurable partition of $I$ into positive-measure sets gives a complemented $\ell^1$ in $L^1(I)$ by conditional expectation; shifting its coordinates absorbs $\R^s$. Taking adjoints gives $L^\infty(I)\oplus\R^s\simeq_{w^*}L^\infty(I)$. The proposition separates the two types. The predual assertion follows by taking adjoints, using the specified weak-star topologies.
\end{proof}
\begin{proposition}\label{cubenoquot}
If $m\ge2$ and $u\ge1$, no $C(H)$, for any compact Hausdorff $H$, admits a bounded linear surjection onto $E_{m,u}$. No weak-star continuity is assumed.
\end{proposition}
\begin{proof}
For metrizable $H$, apply the order-zero case of Lemma \ref{cuberank} to $S=D^uT:C(H)\to L^\infty(Q_m;W)$. The same compatibility equations and bounded plane-wave lifts give $1\ge b(m,u)$, impossible. For arbitrary compact Hausdorff $H$, choose uniformly bounded lifts of the targets $g_{r,\xi}=r^{-u}\cos(r\xi\cdot x-\pi u/2)$ for integer $r$ and a countable dense set $D_0\subset D$. The closed unital real algebra generated by these lifts is isometric to $C(H_0)$ for a compact metrizable $H_0$: use the evaluation map into the countable product of bounded intervals and Stone--Weierstrass. For any $\xi\in D$ and fixed $r$ choose $\xi_r\in D_0$ with $\|g_{r,\xi_r}-g_{r,\xi}\|_{E_{m,u}}\le r^{-1}$, by continuity in frequency. The restriction of $T$ to this algebra still satisfies the moment condition of Lemma \ref{cuberank}, and the same contradiction follows.
\end{proof}
\begin{corollary}
$W^{s,\infty}(Q_d^\circ)\simeq L^\infty(I)$ as Banach spaces if and only if $d=1$ or $s=0$.
\end{corollary}
\begin{proof}
Sufficiency follows above. For necessity, $L^\infty(I)$ is isometric to $C(H)$ for the Stone space of the Lebesgue measure algebra, by representing simple functions as clopen step functions and using uniform density. Apply Proposition \ref{cubenoquot}.
\end{proof}
The weak-star assumption cannot simply be dropped from Proposition \ref{cubeweak}. For $s\ge1$, $C^s(Q_d)$ is a proper norm-closed subspace of $E_{d,s}$ (take a function of one coordinate with a jump in its $s$th derivative). Hahn--Banach gives a nonzero functional $\ell$ vanishing on $C^s(Q_d)$; smooth bounded approximation shows that it is not weak-star continuous. Then $F\mapsto F+\ell(F)1$ is a bounded automorphism with inverse $F\mapsto F-\ell(F)1$, since $\ell(1)=0$, but not weak-star continuous. Classification of arbitrary isomorphisms of nondegenerate $E_{d,s}$ is left open. These endpoint arguments concern $p=\infty$, not the $W^{s,1}$ classification in \cite{hamadsob}.

\medskip
We have now obtained the second result. The lists $v_k(\eta)$ and $v_u(\xi)$ entered the proof only through the directions they determine in finite-dimensional coordinate spaces and through the compatibility of the corresponding fields. This suggests replacing the lists of derivatives by general vector symbols. The remainder of the paper makes this observation precise for Fourier multipliers on tori. The measure-kernel and conditional-atom steps remain the same; it is the localization and slicing that need to be adapted to nonlocal operators.

\section{Projective classification of symbols of Fourier multiplier systems}\label{symbolpart}
We now pass from derivatives on a cube to translation-invariant operators on a torus. For a finite family $\mathcal T=(T_1,\ldots,T_N)$, the space $C^{\mathcal T}(\T^d)$ is obtained by completing trigonometric polynomials in the seminorm $\max_j\|T_jf\|_\infty$ after dividing out its kernel. If the operators have vector symbol $p(\xi)=(p_1(\xi),\ldots,p_N(\xi))$, the field $(T_1f,\ldots,T_Nf)$ at frequency $k$ lies on the line generated by $p(k)$. This is precisely the generalization of the list $v_k(\xi)$ in Section \ref{cubepart}.

For instance, on the two-dimensional torus the gradient has symbol $(s,t)$ up to a common scalar, and the second derivatives have symbol $(s^2,st,t^2)$. The corresponding projective images are a projective line and a conic. We will show that such geometric information can constrain even arbitrary linear surjections. To avoid any assumption that the projective image itself is a complete invariant, we separate necessary conditions from sufficient conditions.

\subsection{Framework and main result}
Let $V$ be a finite-dimensional real Euclidean space and $\T^d=\R^d/(2\pi\Z)^d$. Let $P(k)$, $k\in\Z^d$, be Hermitian orthogonal projections on the complexification $V_{\mathbb C}$ with $P(-k)=\overline{P(k)}$. This symmetry makes the multiplier real-preserving and self-adjoint for the real $L^2$ pairing. Assume that the Fourier multiplier $\calP=P(D)$ is a classical operator of order zero with principal symbol $P_0(\xi)$, a smooth, real, even, degree-zero orthogonal projection of rank one for $\xi\ne0$. Thus $P(k)$ agrees at high frequency with a classical symbol, and in particular $P(k)-P_0(k)=O(|k|^{-1})$. We permit arbitrary projections at finitely many frequencies. Put
\[
\begin{gathered}
 X_P=\{g\in C(\T^d;V):\widehat g(k)\in\ran P(k)\ \forall k\},\\
 \ell_P(\xi)=\ran P_0(\xi),\qquad
 \Gamma_P=\{\ell_P(\xi):\xi\in S^{d-1}\}\subset\Proj(V).
\end{gathered}
\]
All spaces and bounded operators below are real unless otherwise stated. The norm on $X_P$ is the uniform norm. In the main theorem we take $V$ to be spanned by the principal lines. The condition
\begin{equation}\label{generic}
 \sigma\{\xi\in S^{d-1}:\ell_P(\xi)\subset H\}=0
 \quad\text{for every proper linear subspace }H\subset V
\end{equation}
will be called generic spanning. It holds, for example, for real-analytic principal projections on a connected sphere that span $V$: for $v\perp H$, the analytic function $|P_0(\xi)v|^2$ is not identically zero. For $d=1$ the even rank-one projection is constant and $V$ is one-dimensional.

For a finite family $\mathcal T$ of homogeneous scalar multipliers preserving real fields, with nonvanishing vector symbol $p(\xi)$ spanning a real even line (up to a complex scalar), the completion of trigonometric polynomials modulo the zero seminorm for $\max_j\|T_j f\|_\infty$ identifies, up to equivalent norms, with $X_P$, where $P_0(\xi)$ projects onto the real line determined by $p(\xi)$ and $P(k)=P_0(k)$ for $k\ne0$ (extended complex-linearly). The projection at zero is chosen according to the zero-frequency image. Indeed the range of the polynomial map contains every polynomial with these Fourier constraints, and Fej\'er means approximate any continuous constrained field uniformly. This includes homogeneous elliptic differential systems with real coefficients of a common order, after the common phase $i^s$ is removed from the symbols. No boundedness of $\calP$ on all of $C$ is assumed.

\begin{theorem}[Projective obstruction]\label{main}
Let $P,Q$ be as above on $\T^n,\T^m$, with ambient spaces $V,W$ spanned by their principal lines. Suppose $Q$ satisfies \eqref{generic}. If a bounded linear surjection $S:X_P\to X_Q$ exists, then
\begin{equation}\label{rankineq}
 \dim V\geq\dim W.
\end{equation}
If equality holds, there exists a linear isomorphism $L:W\to V$ satisfying
\begin{equation}\label{projective}
 L(\ell_Q(\xi))\in\Gamma_P\qquad(\xi\ne0).
\end{equation}
Equivalently, $[L](\Gamma_Q)\subset\Gamma_P$. The source need not satisfy generic spanning for this one-sided assertion.
\end{theorem}

The statement is about arbitrary bounded linear surjections, not just multipliers or maps commuting with translations. In particular it does not presume a bounded right inverse. The argument follows Section \ref{cubepart}, with a new slicing step for order-zero constraints. The distinction between quotient and complemented-subspace obstructions is central in \cite{gk,gks,st}.

\subsection{Two localization facts and the kernel}
The role of the Leibniz rule in Lemmas \ref{c1osc} and \ref{cuberank} is now played by a compact commutator. We record the two estimates that replace the elementary integration-by-parts estimates.
We record precisely the analytic inputs. If $b\in C^\infty$ is supported in a coordinate cube, $e^{ir\xi\cdot x}b(x)$ is interpreted as a smooth function on the torus, extended by zero. For any order-zero classical Fourier multiplier $A$ with principal symbol $A_0$, and fixed $\xi\ne0$,
\begin{equation}\label{osc}
 A(D)(be^{ir\xi\cdot x})=e^{ir\xi\cdot x}A_0(\xi)b+O_{C^0}(r^{-1}),\qquad r\to+\infty.
\end{equation}
The statement is componentwise for vector or matrix-valued $b$. For negative $r$ the principal symbol is $A_0(-\xi)$; hence the same leading coefficient works for both signs when it is even. To verify the estimate directly, the Fourier coefficient of the localized wave at $k$ is the Euclidean Fourier transform of $b$ at $k-r\xi$ (up to a fixed normalization). In the region $|k-r\xi|\le r|\xi|/2$, the symbol difference is bounded by $C(1+|k-r\xi|)/r$ by the degree-zero symbol estimates. The remaining Fourier sum is $O(r^{-N})$ for arbitrary $N$, by rapid decay and uniform translated-lattice summability. This proves \eqref{osc} in the uniform norm.

For $\beta\in C^\infty(\T^n)$, $[\calP,\beta]$ is of order $-1$ by the classical composition formula. Such an operator acts compactly from $C$ to $C$: its kernel is integrable near the diagonal, with uniformly small integral on diagonal neighborhoods; removing that neighborhood gives continuous-kernel approximants in operator norm. The same kernel estimate gives boundedness from finite measures into $L^1$ on compact manifolds. These are standard negative-order facts; they do not assert $C$-boundedness of the order-zero projector itself. Consequently, if $g\in X_P$, then $\calP(\beta g)=\beta g+[\calP,\beta]g\in X_P$. Idempotence holds in distributions because $P(k)^2=P(k)$.

Let $S:X_P\to L^\infty(\T^m;W)$ be any bounded map (later its range obeys the $Q$ constraint). There is a finite positive measure $\lambda$ on $\T^m\times\T^n$ and a bounded Borel field $B(x,z)\in\mathcal L(V,W)$ with
\begin{equation}\label{kernel}
 \int a(x)Sg(x)\,dx=\int a(x)B(x,z)g(z)\,d\lambda(x,z),\qquad
 (\pi_x)_\#\lambda\le C\,dx.
\end{equation}
Here and below integration on tori may use normalized Haar measure; coordinate Lebesgue measure differs by a constant. For completeness, on finite sums $F(x,z)=\sum_i a_i(x)g_i(z)$ the functional $\sum_i\int a_i Sg_i$ is bounded, coordinate by coordinate, by $C\int\sup_z|F(x,z)|\,dx$. This follows from the pointwise operator-norm bound for rational linear combinations of the finitely many $g_i$ outside a common null set and then by density for real combinations. Extend each coordinate by Hahn--Banach with this integral norm; the Riesz representation theorem gives finite measures. Their total variations are dominated in the first marginal by $C\,dx$, by testing functions supported in open output sets and regularity. Their sum and the Radon--Nikodym derivatives give $\lambda,B$. The identical construction works with any compact metrizable input $K$ and $X=C(K)$, with $V=\R$.

Disintegrate over the input variable:
\[
 \lambda(dx,dz)=\lambda_z(dx)\,\nu(dz),\qquad
 \mathcal A=\{(x,z):\lambda_z\{x\}>0\}.
\]
We use Borel probability kernels; the atom set is Borel by diagonal integration. No absolute continuity of $\nu$ is required. Write $A_0(\xi)=I-Q_0(\xi)$ and $\mathcal A_Q=I-\calQ$. Assume from now on that $\mathcal A_Q Sg=0$ distributionally. The notation $\mathcal A$ always denotes the conditional-atom set, not the operator.

\subsection{Full rank on conditional atoms}\label{ranksec}
This is the analogue of Lemma \ref{cuberank}; the proof uses the same averaging of oscillations on nonatomic fibres.
\begin{lemma}\label{fullrank}
Suppose that $Q$ satisfies \eqref{generic}, and $S$ admits uniformly bounded lifts of the localized $Q$-waves constructed below (in particular this holds if $S:X_P\to X_Q$ is surjective). In each nonempty output coordinate cube $U$ there are conditional atoms of positive $\lambda$-measure on which $B$ has rank $\dim W$. The same assertion holds with scalar input $C(K)$ for compact metrizable $K$.
\end{lemma}
\begin{proof}
Choose a nonnegative, nonzero $a\in C_c^\infty(U)$ and $b\in C_c^\infty(U)$ equal to one on $\supp a$. Let $D=\{\xi:1<|\xi|<2\}$. By generic spanning and Fubini, for almost every $\xi\in D$,
\begin{equation}\label{incidence}
 \ell_Q(\xi)\not\subset\ran B(x,z)\quad\text{for $\lambda$-a.e. $(x,z)$ with }\rank B<\dim W.
\end{equation}
The incidence relation is Borel, as can be seen with the matrix rank test using $Q_0(\xi)$.

Put $M=1_{\mathcal A^c}B$. With coordinates $x\in U$, expansion of the square and the Riemann--Lebesgue lemma give
\begin{equation}\label{wiener}
 \int_D\int\left|\int_U a(x)e^{ir\xi\cdot x}M(x,z)\,d\lambda_z(x)\right|^2d\nu(z)d\xi\longrightarrow0.
\end{equation}
Indeed for distinct $x,x'$ the integral of $e^{ir\xi\cdot(x-x')}$ over $D$ tends to zero, and the diagonal contributes zero since $M$ vanishes at the atoms. The bounded integrand permits dominated convergence. Select a subsequence of positive integers for which \eqref{wiener} tends to zero in the inner integral for almost every $\xi$. Fix one such $\xi$ satisfying \eqref{incidence}, and choose $w\in\ell_Q(\xi)$ with $|w|=1$. The smooth fields
\[
 v_r=\calQ\bigl(b(x)\cos(r\xi\cdot x)w\bigr)
       = b(x)\cos(r\xi\cdot x)w+O_{C^0}(r^{-1})
\]
belong to $X_Q$ and are uniformly bounded by \eqref{osc}. Choose bounded lifts $g_r\in X_P$ with $Sg_r=v_r$. In the weak-star variant below it suffices to have the single moment condition
\begin{equation}\label{moment}
 \int a(x)\cos(r\xi\cdot x)Sg_r(x)\,dx\longrightarrow \tfrac12 w\int a(x)\,dx.
\end{equation}
On $U\times\T^n$ pass to a further subsequence so that $h_r=\cos(r\xi\cdot x)g_r(z)$ converges weak-star in $L^\infty(\lambda|_{U\times\T^n};V)$ to $h$. This is sequential by separability of $L^1$ for finite Borel measures on compact metric spaces.

We show that $A_0(\xi)Bh=0$ almost everywhere on this cube. For any $c\in C_c^\infty(U)$, $\beta\in C^\infty(\T^n)$, replace $\beta g_r$ by $\calP(\beta g_r)$ in \eqref{kernel}. The difference is a relatively compact family in $C$, by the commutator fact. The corresponding kernel integral against $c(x)\cos(r\xi\cdot x)A_0(\xi)$ tends to zero: for each fixed input field the first marginal bound and Riemann--Lebesgue give decay, and a finite net makes it uniform on a relatively compact family. For the main term, test $\mathcal A_Q S(\calP(\beta g_r))=0$ against $c(x)\cos(r\xi\cdot x)$ times constant vectors and apply \eqref{osc} to the self-adjoint multiplier $\mathcal A_Q$. Its error is $O(r^{-1})$ in the uniform norm, while $S(\calP(\beta g_r))$ is bounded in $L^\infty$. Thus
\[
 \int c(x)\beta(z)A_0(\xi)B(x,z)h_r(x,z)\,d\lambda=o(1).
\]
Density of products implies the claimed identity for $h$. In the $C(K)$ case use $\beta\in C(K)$ directly, with no commutator.

By \eqref{incidence}, $Bh=0$ at rank-deficient pairs, since $Bh\in\ell_Q(\xi)$. The contribution from $\mathcal A^c$ to the tested integral tends to zero by \eqref{wiener} and Cauchy--Schwarz in $\nu$, using $\sup_r\|g_r\|_\infty<\infty$ and taking the real part of the exponential. If $E=\mathcal A\cap\{\rank B=\dim W\}$, then \eqref{kernel} and \eqref{moment} yield
\[
 \int_{E\cap(U\times\T^n)} a(x)B(x,z)h(x,z)\,d\lambda
 =\tfrac12 w\int a(x)\,dx\ne0.
\]
In particular $E\cap\{a>0\}$ has positive measure. This proves the lemma and \eqref{rankineq}.
\end{proof}

\subsection{Slicing with an absolutely continuous error}\label{slicesec}
This is the replacement for the primitive in Lemma \ref{cubeslice}. Fix a coordinate cube $U$ small enough that $|\xi\cdot x|<\pi$ on $U$ for unit $\xi$ (translate the origin if necessary), and fix $a\in C_c^\infty(U)$, $a\ge0$. For a unit vector $\xi$, write $s(x)=\xi\cdot x\pmod{2\pi}$ on $U$ and $F(x,z)=(s(x),z)$. The variable $t$ below lies on $\T^1$, with normalized Haar measure $dt$.

\begin{lemma}[Slice constraint]\label{slice}
For almost every $(x,z)\in\mathcal A$ with $a(x)>0$,
\begin{equation}\label{slicewave}
 \forall\xi\in S^{m-1}\quad\exists\eta\in S^{n-1}:
 \quad A_0(\xi)B(x,z)P_0(\eta)=0.
\end{equation}
No surjectivity or generic spanning is needed here.
\end{lemma}
\begin{proof}
First fix a direction $\xi$ with the following no-collision property:
\begin{equation}\label{collision}
 \int\iint_{U\times U}1_{\{x\ne x',\ s(x)=s(x')\}}\,d\lambda_z(x)d\lambda_z(x')d\nu(z)=0.
\end{equation}
This holds for surface-almost every direction by Fubini (for $m=1$ it holds for both signs). The coordinate range ensures no wrap-around collisions. Let
\[
 \rho=F_\#(\lambda|_{U\times\T^n}),\quad
 G=\{(t,z):\lambda_z(U\cap\{s=t\})>0\}.
\]
Each $z$-section of $G$ is countable. Therefore $(dt\otimes\nu)(G)=0$ and $(dt\otimes dz)(G)=0$. By \eqref{collision}, for $\rho$-almost every $(t,z)\in G$ the mass in the corresponding projection fibre is concentrated at one $x$. This $x=X_*(t,z)$ is Borel, for instance by taking the conditional weighted coordinate average of that fibre. Also $F^{-1}(G)=\mathcal A\cap(U\times\T^n)$ modulo the restricted measure. The $t$-marginal of $\rho$ is absolutely continuous by the first marginal bound in \eqref{kernel} and integration in Euclidean coordinates.

For $r\in\Z$, the test $a(x)e^{ir s(x)}$ is globally smooth after zero extension. By \eqref{osc} and evenness,
\begin{equation}\label{error}
 \bigl[\mathcal A_Q(ae^{ir s}I_W)\bigr]^{\mathsf T}=ae^{ir s}A_0(\xi)+E_r(x),\qquad
 \|E_r\|_\infty\le C_\xi(1+|r|)^{-1}.
\end{equation}
For $r=0$ increase the constant; the error there need not be small. Complex tests here merely abbreviate their real and imaginary parts. The multiplier is applied to the columns and the transpose converts the result to row tests; self-adjointness holds in the bilinear distributional pairing because $Q(-k)^\mathsf T=Q(k)$. Pairing $\mathcal A_Q Sg=0$ with these tests and using \eqref{kernel} gives, for every $g\in X_P$,
\begin{equation}\label{momentslice}
 0=\int_U ae^{ir s} A_0(\xi)B g\,d\lambda
       +\int E_r(x)B(x,z)g(z)\,d\lambda(x,z).
\end{equation}

Set $F_r(z)=\int E_r(x)B(x,z)\,d\lambda_z(x)$. By \eqref{error}, $\sum_r\|F_r\|_{L^2(\nu)}^2<\infty$. Fourier synthesis in $L^2(dt\otimes\nu)$ produces a measurable matrix field $H(t,z)$ with
\[
 \int e^{irt} H(t,z)\,dt=F_r(z)\quad (r\in\Z),\qquad H\in L^2(dt\otimes\nu).
\]
The signs are fixed by taking the series $\sum_r e^{-irt}F_r(z)$. The field is real almost everywhere by conjugate symmetry. The correction measure $H\,dt\,d\nu$ gives no mass to $G$. Introduce the finite matrix-valued measure
\begin{equation}\label{matrixmeasure}
 M=F_\#(aA_0(\xi)B\,\lambda|_{U\times\T^n})+H\,dt\,d\nu,
 \qquad \tau=\rho+dt\otimes\nu.
\end{equation}
We have $M=R\tau$ with $R\in L^1(\tau)$, and on $G$,
\begin{equation}\label{density}
 R(t,z)=a(X_*(t,z))A_0(\xi)B(X_*(t,z),z)\quad\rho\text{-a.e.}
\end{equation}
This is the precise point where square summability, rather than a mere $o(1)$ error, is used. It also explains why no absolute continuity hypothesis on $\nu$ is needed.

The $t$-marginal of $\tau$ is absolutely continuous, so write $\tau(dt,dz)=dt\,\tau_t(dz)$ with finite positive $\tau_t$ for almost every $t$. From \eqref{momentslice} and uniqueness of Fourier coefficients of finite measures on the circle, the function $t\mapsto\int R(t,z)g(z)\,d\tau_t(z)$ vanishes almost everywhere for every $g\in X_P$. Take a countable dense set in $X_P$ and use $\int|R|\,d\tau_t<\infty$ to obtain a common full-measure set of $t$ on which the matrix measure
\[
 \mu_t=R(t,\cdot)\tau_t
\]
annihilates $X_P$ in every row. Testing against $\calP f$ for smooth $V$-valued $f$ shows that $\calP$ applied to each transposed row of $\mu_t$ is zero distributionally. Thus, writing the rows together as a single vector measure, the constraint is a block-diagonal classical order-zero operator with principal action $R\mapsto R P_0(\eta)$ (in row notation).

We use the singular-measure theorem of Banica--Burq \cite[Theorem 1.11 and the extension following it]{bb}: if a finite vector measure is constrained by a classical order-zero pseudodifferential operator with an $L^1$ right-hand side, then its singular polar lies in the union of the kernels of the principal symbol over nonzero cotangent directions. This local version applies on the torus: multiply by a chart cutoff; the resulting commutator has order $-1$ and sends measures to $L^1$ locally, and localized torus operators are classical Euclidean operators modulo smooth kernels. Output cutoffs reduce the right-hand side to compactly supported $L^1$ fields. Applying the theorem to the \emph{whole} matrix measure is essential, since it supplies a single $\eta$ for all rows, not one direction per row.

Since $(dt\otimes dz)(G)=0$, for almost every $t$ the section $G_t$ is Lebesgue null. At $\tau_t$-almost every point of $G_t$ with $R\ne0$, the polar of the singular part of $\mu_t$ equals $R/|R|$, and the theorem gives some $\eta$ with $RP_0(\eta)=0$. If $R=0$ the same assertion is automatic. Integrating in $t$, using \eqref{density}, and pulling back the measure by $F$ proves \eqref{slicewave} for this fixed $\xi$, outside a $\lambda$-null set on $\mathcal A\cap\{a>0\}$.

Choose a countable dense set of directions satisfying \eqref{collision} and intersect the corresponding full-measure sets. The function
\[
 \xi\longmapsto\min_{\eta\in S^{n-1}}\|A_0(\xi)B(x,z)P_0(\eta)\|
\]
is continuous for each fixed matrix $B(x,z)$, by compactness of the sphere. Its vanishing on the dense set implies its vanishing everywhere. This proves the required simultaneous quantifier.
\end{proof}

\begin{proof}[Proof of Theorem \ref{main}]
Lemma \ref{fullrank} gives the dimension inequality. At equality it gives a positive-measure set of conditional atoms with invertible $B$ and $a>0$, for a fixed choice of $a$ in a small coordinate cube. Choose one such pair in the full-measure set of Lemma \ref{slice}. For every $\xi$ there is $\eta$ such that $B\ell_P(\eta)\subset\ker A_0(\xi)=\ell_Q(\xi)$. Both lines are nonzero and $B$ is invertible, so $B\ell_P(\eta)=\ell_Q(\xi)$. Take $L=B^{-1}$. No compatibility of the various choices of $\eta$ is required.
\end{proof}

\begin{corollary}[Finite-dimensional stability]\label{finite}
The conclusions of Theorem \ref{main} still hold if a surjection is given from $X_P\oplus F$ onto $X_Q\oplus G$, where $F,G$ are arbitrary finite-dimensional spaces.
\end{corollary}
\begin{proof}
Compose the given surjection with projection onto $X_Q$ and write the resulting map as $S_0 g+S_1 f$. Both summands have range in $X_Q$. The bounded lifts $(g_r,f_r)$ of the target waves yield bounded $g_r\in X_P$. Since $F$ is finite-dimensional, $S_1 f_r$ ranges over a relatively compact subset of $C(\T^m;W)$, so its contribution to the tested moment \eqref{moment} tends to zero by Riemann--Lebesgue and a finite-net argument. Thus $S_0$ satisfies the rank lemma's moment condition. The slice lemma applies directly to $S_0$, regardless of whether $S_0$ is surjective. The same choice of full-rank conditional atom proves the corollary.
\end{proof}

\subsection{Consequences for quotient and isomorphism problems}
\begin{corollary}[The scalar $C(K)$ class]\label{ck}
If $Q$ satisfies generic spanning and $\dim W\ge2$, then $X_Q$ is not a quotient of $C(K)$ for any compact Hausdorff $K$. If $\dim W=1$, then $X_Q$ is isomorphic to $C([0,1])$.
\end{corollary}
\begin{proof}
For compact metrizable $K$, the first assertion is Lemma \ref{fullrank} with scalar input. For general $K$, suppose $T:C(K)\to X_Q$ is onto. Since $X_Q$ is separable, select a countable dense subset of its unit ball and lifts $f_j$ of these elements with uniformly bounded norm, by the open mapping theorem. Let $K'$ be the compact metrizable image of $K$ under the map $x\mapsto(f_j(x))_j$. The subspace of $C(K)$ pulled back from $C(K')$ contains all the $f_j$. Its restriction under $T$ is onto: approximate a unit target vector to accuracy $1/2$ by one of the chosen images, repeat on the normalized residual, and sum the lifts in this closed subspace. This reduces to the metrizable case.

For $\dim W=1$, all sufficiently large $Q(k)$ equal the identity, because they are projections converging to the rank-one identity. The space $X_Q$ is a finite-codimensional subspace of scalar $C(\T^m)$. By Miljutin's theorem \cite{miljutin}, $C(\T^m)\simeq C([0,1])$, and every finite-codimensional subspace of the latter is isomorphic to it. For the last fact, Miljutin identifies $C(I)$ with $C(I)\oplus\R^h$ for every $h$, so $C(I)$ has a codimension-$h$ subspace isomorphic to itself. Subspaces of the same finite codimension in a Banach space are isomorphic by a finite-dimensional change of coordinates.
\end{proof}

The first assertion strengthens the complemented-subspace conclusion of \cite{gk} in the present smooth, elliptic, generically spanning setting. It does not subsume the arbitrary multiplier theorem in \cite{gks}, whose hypotheses allow, for example, the discontinuous one-sided spectral projector defining the disk algebra. The classes of hypotheses are different.

\begin{corollary}[Algebraic invariants]\label{alg}
Suppose that both systems satisfy generic spanning and that their real projective symbol images have irreducible complex Zariski closures $Z_P,Z_Q$ in the complex projectivizations. If $X_P\simeq X_Q$, then $\dim V=\dim W$ and $Z_P,Z_Q$ are projectively equivalent by the complexification of a real linear isomorphism. In particular their dimension, degree and projective singularity types agree. Even one surjection at equal ambient dimensions forces a projective equivalence of the closures if $\dim Z_P=\dim Z_Q$.
\end{corollary}
\begin{proof}
Theorem \ref{main} gives $L(Z_Q)\subset Z_P$. These are irreducible complex projective varieties; a proper closed subvariety of an irreducible variety has smaller dimension. For an isomorphism apply the theorem in both directions to obtain equal ambient and algebraic dimensions, then apply this observation. For the one-sided assertion the algebraic dimensions were assumed equal.
\end{proof}
For a real polynomial homogeneous symbol $p$, the complex projective closure is irreducible: it is the closure of the rational image of complex projective space, and the real parameter points are Zariski dense in that domain. A real polynomial vanishing on the image vanishes identically after substitution, and the same reasoning works for complex coefficients. This gives exactly the closure of the complex rational image. Real base points are excluded by ellipticity; complex base points cause no difficulty for this closure argument.

\subsubsection{Two systems of the same order}
On $\T^2$ take symbols
\[
 p(s,t)=(s^4,s^2t^2,t^4),\qquad q(s,t)=(s^4,s^3t,t^4).
\]
Both satisfy all hypotheses. Their real projective images are respectively a closed arc and a circle: the first map identifies the signs of $s/t$, whereas the second is injective on $\mathbb{RP}^1$ (including the point at infinity). Hence there cannot be a projective embedding $\Gamma_q\to\Gamma_p$. Their complex closures are respectively an irreducible conic and the irreducible quartic $Y^4=X^3 Z$. Corollary \ref{alg} shows that there are no bounded linear surjections in either direction. Thus the number of operators, differential order, and dimension of the torus, even taken together, do not determine the Banach-space type.

\subsubsection{A continuum of mutually quotient-incomparable spaces}
\begin{theorem}\label{continuum}
For each $\alpha\in\R$, let $X_\alpha$ be the completion of trigonometric polynomials on $\T^2$ modulo constants for the norm given by the three differential expressions
\[
 \partial_1^6 f,\qquad \partial_1^5\partial_2 f,\qquad
 \bigl(\partial_2^6+\partial_1^2\partial_2^4
                  +\alpha\partial_1^4\partial_2^2\bigr)f
\]
(take the maximum of the three uniform norms). If $\alpha\ne\beta$, then neither $X_\alpha\twoheadrightarrow X_\beta$ nor $X_\beta\twoheadrightarrow X_\alpha$ exists as a bounded linear surjection. In particular this gives continuum many distinct Banach-space isomorphism classes with fixed dimension two, order six, and three scalar operators.
\end{theorem}
\begin{proof}
Ignoring the common phase $i^6$, the polynomial symbol is
\[
 p_\alpha(s,t)=(s^6,s^5t,t^6+s^2t^4+\alpha s^4t^2).
\]
If $s\ne0$ the first component is nonzero, and if $s=0$, $t\ne0$ the last component is nonzero. The three polynomials are independent, so the real-analytic principal projection satisfies generic spanning. In projective coordinates $[X:Y:Z]$, the closure of the symbol image is the curve $C_\alpha$ whose affine part $X=1$ is the graph
\[
 z=F_\alpha(y),\qquad F_\alpha(y)=y^6+y^4+\alpha y^2.
\]
Its homogeneous equation is
\begin{equation}\label{curve}
 X^5 Z=Y^6+X^2Y^4+\alpha X^4Y^2.
\end{equation}
The affine graph is irreducible and smooth, and its closure is the entire curve: the homogenization has no factor $X$. The only point with $X=0$ is $o=[0:0:1]$. In the chart $Z=1$, the equation at $o$ has lowest-degree term $X^5$, so $o$ is singular and its unique tangent line is $X=0$. Thus $o$ is the unique singular point of the complex curve, and the line at infinity is intrinsically distinguished by it.

Suppose a real projectivity carries $C_\alpha$ onto $C_\beta$. It must preserve $o$ and the line $X=0$. Its restriction to the affine chart has the form
\[
 y'=a y+b,\qquad z'=c z+d y+e,\qquad ac\ne0,
\]
since fixing $o$ preserves the vertical direction. The graph identity implies
\[
 F_\beta(a y+b)=c F_\alpha(y)+dy+e.
\]
Comparing coefficients of $y^6,y^5,y^4$ gives successively $a^6=c$, $6a^5b=0$, and $a^4=c$. Consequently $b=0$, $a^2=1$, and $c=1$. The coefficient of $y^2$ now gives $\beta=\alpha$. Distinct parameters therefore have projectively inequivalent curves, even though all are of degree six. At equal ambient dimension three a single surjection would imply projective equivalence by Corollary \ref{alg}, since both closures are irreducible curves. This proves the assertion in both directions.
\end{proof}

\begin{remark}
This family gives a classification by the real parameter within a very small class of homogeneous differential systems. It uses a projective invariant beyond degree: the normalized coefficients of the graph after its unique singularity and tangent line are fixed. No claim is made that arbitrary plane curves can be classified this way.
\end{remark}

\subsubsection{The classical differentiability scale on the torus}
For $C^k(\T^d)$ with $k\ge1$, the highest derivative symbol is $\xi^{\otimes k}$ in $\operatorname{Sym}^k\R^d$. The homogeneous highest-derivative norm modulo constants is equivalent to the full $C^k$ norm on mean-zero functions by repeated periodic Poincar\'e inequalities (apply them to the derivatives, which have zero mean). Its constrained field space has zero constant coefficient. The full space is the direct sum of this homogeneous space and the constant coordinate. Corollary \ref{finite} shows that this summand does not affect the dimension or projective obstruction.

It follows that the dimension of the span of the Veronese image, $\binom{d+k-1}{k}$, is an isomorphic invariant for the nondegenerate cases. At equality the two projective inclusions imply equality of the dimensions of the Veronese varieties, hence equality of $d$. For $d\ge2$, the binomial coefficient is strictly increasing with $k$, giving equality of $k$. The exceptional one-dimensional and zero-order cases belong to the scalar $C([0,1])$ class. This recovers the torus analogue of Corollary \ref{cubeclass}; it does not depend on transferring the cube result by a boundary argument.

\subsection{A partial converse: matching parameterized principal symbols}
The obstruction in Theorem \ref{main} concerns an unparameterized projective image. We do not prove that this is a complete invariant. There is, however, a useful positive result when the principal line fields agree as functions of frequency.
\begin{proposition}\label{positive}
Let $P,Q$ be classical Fourier projections on the same torus and the same finite-dimensional ambient space, with $P_0=Q_0$. They need not satisfy generic spanning. Then their constrained spaces are isomorphic after discarding finitely many Fourier modes on each side. If the total real dimensions of the discarded Fourier subspaces agree (in particular if $\rank_{\mathbb C} P(k)=\rank_{\mathbb C} Q(k)$ for every $k$), then $X_P\simeq X_Q$.
\end{proposition}
\begin{proof}
The difference $\calQ-\calP$ is of order $-1$. Thus $A=\calQ|_{X_P}$ and $B=\calP|_{X_Q}$ are bounded as maps to $X_Q$ and $X_P$, respectively, since each is the identity plus a negative-order correction on its domain. On these spaces,
\[
 BA-I=\calP(\calQ-\calP)|_{X_P},\qquad
 AB-I=\calQ(\calP-\calQ)|_{X_Q}.
\]
The right sides are restrictions of compact Fourier multipliers of order $-1$. For any such multiplier $R$, its operator norm on continuous functions with Fourier coefficients zero for $|k|\le M$ tends to zero as $M\to\infty$. Indeed Fej\'er means $F_N$ approximate the identity uniformly on the relatively compact image of the unit ball under $R$; $F_N R$ has finite frequency support and vanishes on all sufficiently high-frequency subspaces. This proves the claim without any norm bound for sharp high-frequency cutoffs uniform in $M$.

All maps commute with the finite Fourier truncations. On the high-frequency subspaces both $BA$ and $AB$ are invertible by Neumann series for sufficiently large $M$. Hence $A$ is a bounded isomorphism there: $BA$ invertible makes it injective and $AB$ invertible makes it onto. The discarded low-frequency spaces are finite-dimensional and complemented by finite Fourier truncation; equal dimensions allow them to be reattached by any linear isomorphism.
\end{proof}
In the exactly homogeneous case a further sufficient condition is a constant real linear change $L$ of the field coordinates and an integral unimodular frequency change $U\in GL(d,\Z)$ satisfying $L\ell_P(k)=\ell_Q(Uk)$ for every nonzero $k$, with compatible zero-frequency subspaces. The corresponding change of torus variables and the pointwise linear map $L$ give the isomorphism directly. Together with Proposition \ref{positive}, this also permits matching lower-order perturbations when the low-frequency ranks agree. In particular the order of a radial scalar factor in a nonvanishing homogeneous multiplier symbol does not by itself affect its constrained space. The relevant datum is the frequency line, not the symbol's scalar normalization.

\begin{corollary}[Lower-order terms and reduction to the principal span]\label{lower}
Let a finite system of real-preserving classical scalar Fourier multipliers of a common upper order $s$ have a nonvanishing vector principal symbol $p_s(\xi)$ determining a smooth real even line for $\xi\ne0$. Some components may have order strictly below $s$. Define $V_0$ to be the real span of these lines. Its completed uniform-norm space, as defined in Section \ref{symbolpart}, is isomorphic to the high-frequency part of the constrained space for the principal lines in $V_0$, plus a finite-dimensional summand. Consequently the dimension and projective obstructions, using $V_0$ rather than the number of all operators, hold for pairs of such systems (under the same generic spanning hypothesis on the target).
\end{corollary}
\begin{proof}
Let $p(k)$ be the full vector multiplier symbol. At $k$ with $p(k)\ne0$ take the Hermitian projection onto $\mathbb C p(k)$, and take zero otherwise. The polynomial image and Fej\'er argument identify the completed space with its constrained field space in the original ambient coordinates. For high frequencies $p(k)$ is nonzero by ellipticity of $p_s$ and the classical expansion. The projection formula $p p^*/|p|^2$ is a classical order-zero symbol there, with principal symbol the real projection onto the principal line. Any exceptional frequencies are finite in number. Compare to the multiplier with exactly this principal projection at nonzero frequencies and zero at frequency zero, first in the original ambient space. Proposition \ref{positive} gives an isomorphism after discarding finitely many modes. The high-frequency part of the latter space is valued in $V_0$, because all Fourier coefficients are in its complexification. It is an $X_P$ space in $V_0$ with the finitely many low projections set to zero. Reattach the finite-dimensional part of the original space and use Corollary \ref{finite}. This permits different orders of lower terms and different ranks at low frequencies without making them part of the principal span.
\end{proof}

\subsection{Weak-star analogue and natural preduals}
Define
\[
 Y_P=\{g\in L^\infty(\T^d;V):\widehat g(k)\in\ran P(k)\ \forall k\}
\]
with the weak-star topology inherited from $L^\infty=(L^1)^*$. It is weak-star closed; its natural predual is $L^1(\T^d;V)/Y_P^\perp$, where $Y_P^\perp$ denotes its annihilator in $L^1$.
\begin{theorem}\label{weak}
Theorem \ref{main} remains true for bounded weak-star continuous surjections $Y_P\twoheadrightarrow Y_Q$. The isomorphism obstructions of Corollary \ref{alg} and Theorem \ref{continuum} therefore hold for weak-star isomorphisms of the corresponding $L^\infty$-constrained spaces and for isomorphisms of their natural preduals.
\end{theorem}
\begin{proof}
Let $S:Y_P\to Y_Q$ be such a surjection. Restrict its domain to $X_P$, obtaining a bounded map into $L^\infty$ satisfying the same distributional output constraint. The kernel construction, compact localization argument and slicing lemma concern just this restricted operator and remain valid.

For the rank argument choose the localized target waves $v_r$ as before and lift them to $G_r\in Y_P$ with $\sup_r\|G_r\|_\infty<\infty$. The Fej\'er means $F_NG_r$ belong to $X_P$, have no greater uniform norm and converge weak-star to $G_r$ as $N\to\infty$. By weak-star continuity of $S$, for each fixed $r$ one can choose $N(r)$ so that $g_r=F_{N(r)}G_r$ satisfies
\[
 \left|\int a(x)\cos(r\xi\cdot x)\bigl(Sg_r(x)-v_r(x)\bigr)\,dx\right|\le r^{-1}.
\]
This is the moment hypothesis \eqref{moment}, which is all Lemma \ref{fullrank} uses. Finish as in Theorem \ref{main}. An isomorphism of natural preduals yields a weak-star homeomorphic isomorphism of their duals by taking the adjoint, proving the last claim.
\end{proof}
This argument does not classify the spaces $Y_P$ under arbitrary Banach-space isomorphisms: the weak-star assumption is used in the approximation of lifted waves.

\subsection{What remains open in this approach}
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=*]
\item Theorem \ref{main} gives a necessary projective inclusion for quotients at equal span dimensions, and Corollary \ref{alg} an algebraic invariant. Neither gives a converse for arbitrary unparameterized symbol images. Different frequency parameterizations may matter. Proposition \ref{positive} proves only the stronger, parameterized sufficient condition.
\item Generic spanning is essential to the proof of full rank as written; smooth symbols with flat portions in a proper subspace need not satisfy it. Likewise the proof does not cover higher-dimensional frequency fibres without additional hypotheses. A general dimension inequality using the ambient span alone would be false for arbitrary fibre ranks: scalar $C(\T^d)$ and a finite vector-valued $C(\T^d)$ are isomorphic by Miljutin's theorem, despite different ambient dimensions.
\item For nonelliptic and anisotropically homogeneous families, the line projection can fail to be a smooth classical degree-zero symbol. The localization and slicing estimates must be re-established, and an appropriate anisotropic singular-measure theorem is needed if the classical one does not apply. 
\item Arbitrary Fourier multipliers already include every closed spectral subspace of $C(\T^d)$: a single symbol $1_E$ gives the uniform closure of the characters indexed by $E\subset\Z^d$ (in the complex category, or with symmetric $E$ in the real category). Their classification is not reduced to smooth homogeneous geometry. 
\item The proof is written as a research draft, with the classical negative-order calculus and the Banica--Burq singular-measure theorem as its external inputs. The localization of the latter and the slicing/disintegration argument deserve independent checking before submission.
\end{enumerate}

\end{document}